\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathcal F}

\newcommand{\eps}{\varepsilon}

\author{Andres Aguilera\\[2pt]{\small Independent Researcher \quad $\cdot$ \quad \href{https://orcid.org/0009-0006-3160-0684}{ORCID 0009-0006-3160-0684}}}
\date{}
\newcommand{\HH}{\mathcal H}
\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathcal C}
\newcommand{\PP}{\mathcal P}
\newcommand{\fr}{X^{O}}
\title{A counterexample to Matayoshi's conjecture\\ on the outer fringe}
\hypersetup{pdfauthor={Andres Aguilera},pdftitle={A counterexample to Matayoshi's conjecture on the outer fringe}}
\begin{document}
\maketitle
\begin{abstract}
Matayoshi conjectured that in a well-graded union-closed family,
every member together with its outer fringe contains an element of
frequency at least $1/2$. We disprove this conjecture. For each fixed
fringe size $r\ge3$, the largest frequency on the member and its fringe
has infimum $1/r$ over inclusion-minimal members. The infimum is never
attained, even though it can be approached with a unique smallest
member. We give a separating example on 24 points with 7206 sets.
The largest local degree is 3494, below 3603, while each of the
12 remaining points is abundant. The example satisfies Frankl's
conjecture, which remains open in general.
\end{abstract}

\section{The local question}

Let $\F$ be a finite family of sets on the finite nonempty ground set
$\bigcup\F$. Write $m=|\F|$, $d(i)=|\{A\in\F:i\in A\}|$ and
$p(i)=d(i)/m$. A point is \emph{abundant} if $p(i)\ge1/2$.
Frankl's 1979 conjecture asserts that every family closed under
binary unions has an abundant point. It remains open. See
\cite[Conjecture~2.1, p.~1296]{F} for the intersection-closed
formulation and \cite{P} for the union-closed formulation.

A path in $\F$ changes one point at each step. It is \emph{tight}
if its length equals the size of the symmetric difference of its
ends. A family is \emph{well-graded} if every pair of members is
joined by a tight path \cite{DF,M}. For $X\in\F$ put
\[
  \fr=\{i\notin X:X\cup\{i\}\in\F\},\qquad
  L(X)=\max_{i\in X\cup\fr}p(i).
\]
Matayoshi \cite[Conjecture~22, p.~12]{M} asked whether $L(X)\ge1/2$
for every $X$ in every well-graded union-closed family. We call
$\fr$ the \emph{outer fringe} of $X$.

For an inclusion-minimal $X$ properly contained in the ground set,
Matayoshi proved this conclusion when $|X\cup\fr|\le5$
\cite[Corollary~19]{M}. His Example~20 has three fringe points,
each of degree 5 in a family of 11 sets, but all points of $X$ are
abundant. His Theorem~21 transfers the existence of an abundant
point to $X\cup\fr$ provided $\F$ is $X$-closed, i.e.,
$\bigcap\mathcal G\in\F$ whenever $\varnothing\ne\mathcal G\subseteq\F$
and $X\subseteq\bigcap\mathcal G$. We show how to make the frequencies
on both parts small at once.

\begin{theorem}\label{main}
Fix an integer $r\ge3$. In every well-graded union-closed family, an
inclusion-minimal member $X$ with $|\fr|=r$ satisfies
\begin{equation}\label{lower}
 L(X)\ \ge\ \frac1r+\frac{(r-2)2^{r-1}}{rm}.
\end{equation}
For every $\eps>0$ there is such a family with $|\fr|=r$,
$|X|<|A|$ for every $A\in\F\setminus\{X\}$, and
$L(X)<1/r+\eps$. Thus $1/r$ is the unattained infimum under
either minimality condition.
\end{theorem}

Taking $r=3$ and $\eps<1/6$ disproves Conjecture~22. Taking $r$
large and then $\eps$ small makes all the frequencies on $X\cup\fr$
arbitrarily small. The 24-point example in Section~\ref{finite}
satisfies Frankl's conjecture. All twelve points outside $X\cup\fr$
are abundant.

\begin{proof}[Proof of the lower bound]
Write $T=\fr$. Each $A\in\F$ distinct from $X$ has a point outside
$X$ by minimality. A tight path from $X$ to $X\cup A$ must start
by adding a point of $A\cap T$ \cite[Lemma~17]{M}. The family also
contains the $2^r$ distinct sets $X\cup V$ for $V\subseteq T$, by
taking unions of the one-point extensions and including $X$ itself.
These sets contribute $r2^{r-1}$ incidences with $T$. Each remaining
set contributes at least one. Hence
\[
 rmL(X)\ \ge\ \sum_{i\in T}d(i)
 \ \ge\ r2^{r-1}+m-2^r=m+(r-2)2^{r-1}.
\]
Dividing by $rm$ gives \eqref{lower}, strictly above $1/r$ for $r\ge3$.
\end{proof}

\section{A construction with one face per fringe point}\label{construction}

The idea is to put most members into $r$ equally large classes.
Class $j$ uses just one fringe point $t_j$ and can vary freely on
one block of auxiliary points. A union across two classes fills
all auxiliary blocks. This allows many such unions to coincide.

Fix $r\ge3$. Take disjoint sets $X$, $T=\{t_1,\ldots,t_r\}$ and
$B=B_1\sqcup\cdots\sqcup B_r$, where each block $B_j$ has $b\ge1$
ordered points. A triple $(Y,V,H)$ denotes $Y\cup V\cup H$ in these
three parts. Define the faces
\[
 \C_j=\{H\subseteq B:B\setminus B_j\subseteq H\}.
\]
Two distinct faces meet only at $B$. Let $\PP$ consist of the
subsets $H$ whose intersection with each block is an initial segment,
possibly empty or full. We use either all of $\PP$ or, for the
finite example, only those $H\in\PP$ satisfying
\begin{equation}\label{restriction}
 H\cap B_r=\varnothing\quad\text{or}\quad
 B_i\subseteq H\ \text{for some }i<r.
\end{equation}
Let $\HH$ be the union of the chosen initial-segment family and
all the faces. Thus we always include every face in full.

For each $j$ let $\A_j\subseteq 2^X$ be well-graded and union-closed
and contain both $\varnothing$ and $X$. Define $\F$ by the following
list, counting coincident sets only once.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Member & Conditions\\
\midrule
$(X,\varnothing,\varnothing)$ & \\
$(X,V,H)$ & $\varnothing\ne V\subseteq T,\ H\in\HH$\\
$(Y,\{t_j\},H)$ & $Y\in\A_j,\ H\in\C_j\setminus\{B\}$\\
$(Y,V,B)$ & $Y\subseteq X,\ \varnothing\ne V\subseteq T$\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{structure}
For either choice of $\HH$, the family $\F$ is union-closed and
well-graded. The member $X$ is inclusion-minimal and $\fr=T$.
\end{lemma}
\begin{proof}
Every member other than $X$ meets $T$, and every $X\cup\{t_j\}$
is present since $\varnothing\in\HH$. This proves both assertions
about $X$.

The union of two initial-segment sets takes the longer segment
in each block. If \eqref{restriction} is imposed and the last
segment of the union is nonempty, one operand already contains a
full earlier block. A union with a member of a face stays in that
face. Thus $\HH$ is union-closed. For two members of $\F$, if one
contains $X$, their union is $X$ or belongs to the second row of
the table. Otherwise their auxiliary parts either have union $B$,
giving the last row, or lie on the same face $\C_j$ below $B$.
Then both use $\{t_j\}$ and we use closure of $\A_j$.

In any union-closed family it suffices to find ascending unit-step
paths between comparable members. Indeed, for arbitrary $A,D$,
follow such a path from $A$ to $A\cup D$ and then reverse one
from $D$ to $A\cup D$. The length is
$|D\setminus A|+|A\setminus D|=|A\triangle D|$.

First take $H\subsetneq H'$ in $\HH$. If $H$ lies in a face we
can add the missing points in any order within that face. Otherwise
$H$ consists of initial segments. If $H'$ also consists of initial
segments, extend the first $r-1$ segments to their targets before
extending the last. This respects \eqref{restriction} whenever
required, since a target on a face automatically satisfies it.
If $H'$ is on face $j$ and has a noninitial segment, fill all
blocks other than $B_j$ in their given orders, leaving $B_r$ until
last among those blocks if $j\ne r$. Then $r\ge3$ ensures a block
$B_i$ with $i\notin\{j,r\}$ is full before $B_r$ is extended. If $j=r$, the last
segment has not changed. We are now on face $j$ and may add the
remaining points of $H'$ freely.

Finally consider a strict inclusion of triples in $\F$. From $X$,
first add any fringe point of the target. Once the first part is
$X$ and the middle part is nonempty, increase the middle and
auxiliary parts to their targets using the paths just proved.
Suppose instead that the initial first part is proper in $X$.
If the target auxiliary part is $B$, first fill the current face
up to $B$ if necessary, then increase the other parts freely.
Otherwise both auxiliary parts lie on the same face $j$ below $B$,
and the initial middle part is $\{t_j\}$. Increase the auxiliary
part first. Both first parts belong to $\A_j$, even if the target
first part is $X$. A tight path between them in $\A_j$ is ascending.
Any extra middle points can only be required when the target first
part is $X$, and can now be added. Each step stays inside the target.
\end{proof}

The family fails $X$-closure. The intersection of $(X,\{t_1\},B)$
and $(X,\{t_2\},B)$ is $X\cup B$, which is absent. Thus
Matayoshi's Theorem~21 does not apply.

\section{Approaching the infimum}

\begin{proof}[Proof of the upper bound in Theorem~\ref{main}]
Fix $r$ and partition $X$ into $r$ groups $G_j$ of size $k\ge1$.
Use $b=2rk$ and all initial-segment sets. Take $\A_j$ to be the
cube $2^{G_j}$ together with a chain from $G_j$ to $X$ adding
the remaining points one at a time. Every chain member contains
every cube member, so unions stay in $\A_j$ and ascending paths
can pass through $G_j$ when going from the cube to the chain.
Thus Lemma~\ref{structure} applies, with
$a=|\A_j|=2^k+(r-1)k$.

A member other than $X$ either properly contains $X$ or has at least
$(r-1)b=2r(r-1)k>rk=|X|$ auxiliary points. Hence $X$ is uniquely
smallest. For each $H\in\C_j\setminus\{B\}$ there are
$a+2^r-2$ members with auxiliary part $H$. There are $a$ choices
with middle part $\{t_j\}$, and every other nonempty middle part
requires first part $X$.

Keep just the members $(Y,\{t_j\},H)$ with $Y\subseteq G_j$ and
$H\in\C_j\setminus\{B\}$. Their number is $N=r(2^b-1)2^k$.
Counting the discarded members on the faces below $B$, then $X$,
the sets off the faces and the sets at $B$, gives
\[
 0\le m-N\le r(2^b-1)\big((r-1)k+2^r-2\big)
       +1+(2^r-1)\big((b+1)^r+2^{rk}\big).
\]
In particular, since $b=2rk$,
\[
 \frac{m-N}{N}
   =O_r\!\left(\frac{k}{2^k}
           +\frac{k^r}{2^{(2r+1)k}}+2^{-(r+1)k}\right)
   \longrightarrow 0.
\]
By weighted averaging, restoring the discarded sets changes
the frequency of each point by at most $(m-N)/m$.

Among the retained sets each $t_j$ has frequency $1/r$. Each point
of $G_j$ occurs in half of class $j$ and nowhere else, giving
$1/(2r)$. A point of $B_j$ is missing only in class $j$, where
$2^{b-1}$ of the $2^b-1$ proper subsets of $B_j$ omit it. Thus its
frequency tends to $1-1/(2r)$. The error bound is uniform over the
points, so $L(X)\to1/r$ as claimed.
\end{proof}

\section{A separating example on 24 points}\label{finite}

Set $r=3$, $b=4$ and impose \eqref{restriction}. Partition $X$
into three ordered triples $Q_1,Q_2,Q_3$. This time $\A_j$ consists
of the cube on $X\setminus Q_j$ followed by the chain adding the
three points of $Q_j$ in order. The same cube and chain argument
gives $a=2^6+3=67$ and the hypotheses of Lemma~\ref{structure}.
The smallest size is nine. Besides $X$, exactly the three sets
$(\varnothing,\{t_j\},B\setminus B_j)$ have this size, since
a proper first part requires at least eight auxiliary points and
one fringe point.

\paragraph{Counting the members.}
Of the $5^3$ initial-segment choices, $4^3$ violate
\eqref{restriction}, since the first two segments must then be
proper and the third nonempty. Of the remaining 61, exactly
$3\cdot4+1=13$ are on faces, leaving 48 off them. Each face has 15 choices below
$B$, each supporting $67+6=73$ members. Hence
\[
 m=1+48\cdot7+45\cdot73+2^9\cdot7=7206.
\]
\paragraph{Degrees on $X\cup\fr$.}
Write $q_{j,u}$ for the point at position $u$ in $Q_j$. It occurs
in $4-u$ members of $\A_j$ and in $32+3=35$ members of each other
$\A_i$. A point $t_j$ occurs for four nonempty middle parts, one
of which is the special singleton on its own face. Consequently
\begin{align*}
 d(q_{j,u})&=1+48\cdot7+15\big(2\cdot35+4-u+3\cdot6\big)
                 +2^8\cdot7=3509-15u,\\
 d(t_j)&=48\cdot4+15(67+3+2\cdot4)+2^9\cdot4=3410.
\end{align*}
The three degrees in each triple are $3494,3479,3464$. In particular
the largest degree on $X\cup\fr$ is $3494<3603=m/2$.

\paragraph{Degrees on $B$.}
For position $u$ in $B_j$, let $h_{j,u}$ count the off-face
initial-segment sets containing that point. For $j=1,2$ there
are $25(5-u)-16(4-u)$ allowed choices containing it. Indeed,
of the $5-u$ possible lengths for this segment, $4-u$ are proper
and each of these excludes $4\cdot4$ choices for the other two.
For $j=3$
there are $(25-16)(5-u)$, since the last segment is nonempty.
In either case $13-u$ choices lie on faces, namely $4-u$ on
its own face below $B$, eight on the others below $B$, and $B$
itself. Thus $h_{j,u}=48-8u$ for $j=1,2$ and $32-8u$ for $j=3$.
Among the 45 face sets below $B$, the point occurs in $30+7=37$.
Its degree is therefore
\[
 7h_{j,u}+37\cdot73+2^9\cdot7=6285+7h_{j,u}.
\]
The table lists the degrees in order within each indicated block.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Block & 1 & 2 & 3 & 4\\
\midrule
$Q_1,Q_2,Q_3$ (each) & 3494 & 3479 & 3464 & \textemdash\\
$T$ & 3410 & 3410 & 3410 & \textemdash\\
$B_1,B_2$ (each) & 6565 & 6509 & 6453 & 6397\\
$B_3$ & 6453 & 6397 & 6341 & 6285\\
\bottomrule
\end{tabular}
\end{center}
All twelve auxiliary points are abundant. Thus the example satisfies
Frankl's conjecture.

\paragraph{Separation.}
The family is \emph{separating}, meaning that distinct points have
distinct incidence columns. Its union is the full ground set and
its intersection is empty since $X$ and $(\varnothing,T,B)$ are
disjoint. For either point of a pair, a tight
path from a member omitting it to one containing it has a step
changing just that point. At one end of the step the pair is separated.

\paragraph{Exact checks.}
Two programs independently generate the family. The Python program
assembles the sets in the table of Section~\ref{construction} and
compares their incidence columns. The C++17 program tests all $2^{12}$
auxiliary subsets for membership in $\HH$ and uses bit masks for
the resulting sets. Both recover the four smallest members, $\fr=T$,
all 24 degrees and separation of all 276 pairs of points.

Python tests union closure on all $25\,966\,821$ unordered pairs
including the diagonal. C++ tests all $51\,926\,436$ ordered pairs.
For each $A\in\F$ both programs compute
$E(A)=\{i\notin A:A\cup\{i\}\in\F\}$. They check that
$E(A)\cap D\ne\varnothing$ for all $50\,248\,112$ ordered pairs
with $D\not\subseteq A$, including the $1\,671\,118$ strict
inclusions $A\subsetneq D$. Iteration with $D$ fixed reaches
$A\cup D$. In particular the $38\,031$ upward unit steps are
exactly the covers in the inclusion order.

\section*{Acknowledgments and AI-assisted research}
AI tools assisted in developing and checking the proofs, writing
the verification code and preparing the manuscript. The proofs
are independent of the finite checks. The results have not been
formally verified. The literature search does not establish priority.

\smallskip
\noindent\textit{Licenses.} The text is under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
and the code under the MIT License.

\end{document}